\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage[letterpaper,left=1.02in,right=1.02in,top=1in,bottom=1in]{geometry}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Signed Haar sums and weighted discrepancy in three dimensions},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\M}{\mathcal M}

\newcommand{\cL}{\mathcal L}
\newcommand{\KL}{\mathop{\rm KL}\nolimits}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\un}[1]{\norm{#1}_\infty}
\newcommand{\A}{\mathcal A}
\title{\vspace{-2.2em}\bfseries Signed Haar sums and weighted discrepancy\\in three dimensions}
\author{Mingchang Liu}
\date{}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\vspace{-1.7em}
\begin{abstract}
We prove the signed and generic signed small ball inequalities in three dimensions. Consider a sum of supremum-normalized Haar functions on dyadic boxes of volume at least $2^{-n}$. If a fraction $\theta$ of all dyadic boxes of volume $2^{-n}$ carry coefficients of modulus one, the supremum norm of the sum is at least $c\theta(n+1)^{3/2}$. All other coefficients in the sum are unrestricted. We also prove a star discrepancy lower bound of $c_\mu(\log m)^{3/2}/m$ for $m$ nodes with arbitrary real weights whenever the target probability measure $\mu$ has a nonzero absolutely continuous part. Both proofs adapt Wengiel's entropy method by preserving the masses of selected boxes.
\end{abstract}

\section{Introduction}

How well can a sum of $m$ weighted box indicators approximate $xyz$ on the unit cube? Even if the boxes overlap and their weights have either sign, the uniform error is at least a constant times $(\log m)^{3/2}/m$. The same bound, with a constant depending on $f$, holds for any fixed $C^3$ function whose mixed derivative $\partial_x\partial_y\partial_z f$ is nonzero somewhere. All boxes have sides parallel to the axes.

To state the bound, let $p_1,\ldots,p_m\in[0,1)^3$, let $w_1,\ldots,w_m$ be real, and put
\[
 D_\mu(x)=\sum_{j=1}^m w_j\ind_{\{p_j<x\}}-\mu([0,x)),
 \qquad x\in[0,1]^3 .
\]
The inequality $p_j<x$ is strict in every coordinate. We call $\un{D_\mu}$ the star discrepancy. Here $\|\cdot\|_\infty$ is the Lebesgue essential supremum. For $D_\mu$ it agrees with the supremum, by approximation from below in each positive coordinate. Write $\A$ for the functions $u(y,z)+v(x,z)+w(x,y)$ with bounded measurable summands.

For Lebesgue measure the target is $xyz$. Inclusion--exclusion writes each box indicator as a signed sum of at most eight upper-orthant indicators almost everywhere. This proves the claim for $xyz$ once we have the following theorem. Corollary~\ref{cor:boxes} treats the smooth case.

\begin{theorem}\label{th:disc}
Suppose that a probability measure $\mu$ on the unit cube has a nonzero absolutely continuous part. For $m\ge2$ and every choice of nodes and real weights,
\begin{equation}\label{eq:disc}
 \inf_{v\in\A}\un{D_\mu+v}
 \ \ge\ c_\mu\frac{(\log m)^{3/2}}{m}.
\end{equation}
For fixed $M,\beta>0$, the constant is uniform over targets dominating a measure of mass at least $\beta$ with density bounded by $M$.
\end{theorem}

For Lebesgue measure, Wengiel \cite[Theorem~1.5(i)]{W} proved the lower bound of order $(\log m)^{3/2}/m$ for $\un{D_\mu}$ when $w_j=1/m$. His Theorem~3.1 and Corollary~9.2 give $(\log m)/m$ for real weights. He asked in \cite[\S9.4]{W} whether the exponent $3/2$ persists for arbitrary real weights. Theorem~\ref{th:disc} answers this question without restricting $\sum_j|w_j|$ or $\sum_j w_j$.

The singular part may have mass arbitrarily close to one. Some restriction is needed, since a measure supported on one line parallel to an axis admits error $O(1/m)$ by one-dimensional quantiles. M.~Ullrich \cite[Theorem~1.1 and Corollary~1.2]{U} gives stronger lower bounds for specially chosen measures, including a fixed atomic example along a subsequence. Ullrich \cite[p.~2]{U} also discusses Chen's earlier estimates \cite{Chen} for densities in the range $1<p<\infty$.

\subsection*{The signed small ball problem}
For a half-open dyadic interval $I\subset[0,1)$ let $h_I$ equal $1$ on its left half, $-1$ on its right half and zero elsewhere. Write $h_R=h_Ih_Jh_K$ for the tensor product on $R=I\times J\times K$. Its shape $(i,a,b)$ records the three depths, so $|I|=2^{-i}$, $|J|=2^{-a}$ and $|K|=2^{-b}$. Fix an integer $n\ge0$, set $H=n+1$ and consider
\[
 F=\sum_{|R|\ge 2^{-n}}a_R h_R,\qquad B=\un{F},\qquad
 \mathcal D_n=\{R:|R|=2^{-n}\}.
\]
All $a_R$ are real. The shell $\mathcal D_n$ has $S=H(H+1)/2$ shapes, each of total volume one. The symbol $\lesssim$ hides an absolute constant unless otherwise indicated.

\begin{theorem}\label{th:haar}
Mark any family $\M\subseteq\mathcal D_n$, write $E=\bigcup_{R\in\M}R$, and suppose $|a_R|\le M$ on $\M$. If at most $d$ first depths occur among the marks and at most $d$ shapes occur at each such depth, then
\begin{equation}\label{eq:haar}
 \sum_{R\in\M}|R|a_R^2 \ \lesssim\ M\sqrt d\,|E|\,B .
\end{equation}
All other coefficients with $|R|\ge2^{-n}$ are unrestricted.
\end{theorem}

Taking $d=H$ and marking the coefficients of modulus one gives the following consequence.

\begin{cor}\label{co:signed}
If a fraction $\theta$ of the shell coefficients have modulus one, then
$B\gtrsim\theta H^{3/2}$. In particular $B\gtrsim H^{3/2}$ for a full shell of signs, or for shell coefficients in $\{0,1,-1\}$ with at most half zero.
\end{cor}
\begin{proof}
The left side of \eqref{eq:haar} is $\theta S$ and $|E|\le1$.
\end{proof}

These are the three-dimensional cases of Bilyk's Conjectures~6 and~7 \cite[(2.116)--(2.117)]{B}, with the additional freedom to choose arbitrary coarser terms. For a full shell of signs the exponent $3/2$ is optimal. With independent fair signs and no coarser terms, each of $2^{3H}$ grid values is a sum of $S$ signs. A union bound using the tail estimate $2\exp(-t^2/(2S))$ gives $B\lesssim\sqrt{HS}$ for some choice.

The unrestricted small ball conjecture \cite[Conjecture~1.1]{BLV} asks whether
\begin{equation}\label{eq:open}
 \sum_{R\in\mathcal D_n}|R|\,|a_R|\ \lesssim\ \sqrt H\, B .
\end{equation}
Theorem~\ref{th:haar} gives this if the nonzero shell magnitudes are comparable. We also prove a version for varying magnitudes in Section~\ref{sec:scales}. For general real coefficients our argument still loses a logarithm.

\subsection*{Earlier results}
Bilyk and Lacey \cite{BL} and Bilyk, Lacey and Vagharshakyan \cite{BLV} obtained power improvements over the orthogonality bound. For signs, see \cite{signs} and the conditional expectation argument of Bilyk, Lacey, Parissis and Vagharshakyan \cite[Theorem~4.1]{BLPV}. The latter gives the exponent $9/8$ on the part of the shell with first depth at most $n/2$. Averaging in the first variable at depth $\lfloor n/2\rfloor+1$ gives the same bound on the full signed shell without coarser terms. For the signed bound under a splitting condition, see Karslidis \cite{K1,K2}.

Wengiel \cite[Theorem~1.2 and Corollary~1.3]{W} obtained the conjectured powers up to logarithmic losses, including coarser terms. Neumayer \cite[Theorem~1.1]{N} gives a single logarithm in \eqref{eq:open} and permits some finer terms. His weighted discrepancy theorem \cite[Theorem~5.2]{N} is stated for dimensions at least four. For densities bounded above and away from zero, we deduce from his argument the three-dimensional estimate \eqref{eq:disc} with $\log\log m$ lost in the denominator for $v=0$ and large $m$. Indeed, in his notation the empty-box estimate gives $H_n(D_\mu)\gtrsim H^2 2^{-n}$ for $2m\le2^n<4m$. The tail estimate on p.~20 gives $T_{n,0}(D_\mu)\lesssim H^3\un{D_\mu}^2$. Apply \cite[Proposition~4.2 and (4.11)]{N} with $\tau=2$, $A=3$ and $a_0\gtrsim H^{-1/2}/\log(eH)$.

\subsection*{Why the two estimates go together}
Take a Haar coefficient in $x$ only. On $J\times K$ a difference in $y$ followed by a difference in $z$ kills any function $u(y)+v(z)$. For a shell box $I\times J\times K$, taking each pair of arguments on opposite halves gives $4a_R$. For discrepancy it kills every point term if the box contains no node in its interior. The target measure then supplies the entire mixed difference.

We adapt Wengiel's proof of the three-dimensional discrepancy bound. His tilt and disjoint windows \cite[Lemmas 7.2--7.3]{W}, the two representations of a hyperbolic secant density \cite[(7.13)]{W}, and the comparison and correction of conditional tests \cite[Lemmas 7.8--7.10 and 7.16]{W} underlie our argument.

The difficulty is that the change of measure can move mass off just the boxes one wants to count. We choose the centers of the successive changes of measure to preserve those masses. For general targets, mass may concentrate along nested first-coordinate intervals. The auxiliary minimizations in Section~\ref{sec:proof} preserve the masses of the remaining parts of the boxes. Section~\ref{sec:boxes} shows that the discarded paths cost little in entropy.

The square root in \eqref{eq:haar} comes from testing an entire row of shapes at once. For a fixed first depth the transverse tests are nearly orthogonal martingale differences. Correcting each test to give exact cancellation costs a factor of order $d^{-1/2}$ per test, small enough to sum the errors by Cauchy--Schwarz.

\section{A local estimate}\label{sec:local}

We work on the finite grid with $n+2$ binary digits on each axis. A grid function is constant on each cell. We use the uniform law $U$, identify grid sets with unions of cells and write $\int$ for uniform integration. We use the same letter for a grid law and its density relative to $U$, and write $\KL(P\|Q)=\int\log(dP/dQ)\,dP$ with natural logarithms.

For a grid function $F$, a first-coordinate interval $I$ and a marked box $R=I\times J\times K$, put
\[
 A_I(y,z)=\frac1{|I|}\int_I h_I(x)F(x,y,z)\,dx .
\]
For any transverse function $A$ write
\[
 [A]=A(y_-,z_-)-A(y_-,z_+)-A(y_+,z_-)+A(y_+,z_+).
\]
Here $y_-,y_+$ are in the left and right halves of $J$ respectively, and similarly for $z_-,z_+$ in $K$. Write $\omega_R(A)$ for the supremum of the absolute four-point difference over \emph{any} two points in each interval, without the half restrictions. It vanishes exactly for additive functions $u(y)+v(z)$ on $J\times K$.

\subsection*{Preserving the marked boxes}
Choose $\M\subseteq\mathcal D_n$ as in Theorem~\ref{th:haar} and take $d\ge1$. Let $\mathcal I$ be the set of first depths of marks, called rows. For each interval $I$ of depth $i\in\mathcal I$, let the centering space $\cL_I$ consist of transverse grid functions additive on each rectangle $J\times K$ for which $I'\times J\times K$ is marked with $I'\supseteq I$. The two summands may be chosen separately on each rectangle. In particular $\cL_I$ contains indicators of transverse dyadic rectangles with depth sum at most $n-i+1$. Indeed the defining rectangles have depth sum at least $n-i$, so the indicator cannot strictly refine both sides of a defining rectangle.

Starting with $\rho_{[0,1)}(y,z)=1$, construct transverse densities down the first-coordinate tree. For a parameter $\lambda>0$, choose $u_I\in\cL_I$ minimizing
\[
 \int \rho_I\log\cosh\bigl(\lambda(A_I-u_I)\bigr)\,dy\,dz,
 \qquad f_I=\lambda(A_I-u_I).
\]
At unlisted depths put $f_I=0$. The child densities are, in left-to-right order,
\begin{equation}\label{eq:split}
 \rho_I(1+\tanh f_I),\qquad \rho_I(1-\tanh f_I).
\end{equation}
All densities are positive. The minimum exists and is unique by coercivity and strict convexity on the finite-dimensional space. The first variation gives
\begin{equation}\label{eq:variation}
 \int\rho_I(\tanh f_I)u\,dy\,dz=0 \qquad(u\in\cL_I).
\end{equation}
In particular the two children have mass one. The density at the leaf containing $x$ defines a law $\rho$ on the whole grid. Write $I_i(x)$ for the interval of depth $i$ containing $x$ and $f_i=f_{I_i(x)}(y,z)$.

\begin{lem}\label{lem:tilt}
Each marked box has $\rho(R)=|R|$, and $\rho=1$ off $E=\bigcup_{R\in\M}R$. Moreover
\begin{align}
 \mathcal B
 &:=\KL(\rho\|U)+\E_\rho\sum_{i\in\mathcal I}\log\cosh f_i
   =\E_\rho\sum_{i\in\mathcal I}f_i\tanh f_i \notag\\
 &=\lambda\int(\rho-1)F\ \le\ 2\lambda |E|\un F .\label{eq:energy}
\end{align}
\end{lem}

\begin{proof}
For a mark of first depth $i$, its transverse indicator belongs to every centering space along the preceding path. By \eqref{eq:variation}, its transverse mass stays fixed down to depth $i$. Later splits average back to the parent, proving the first assertion. At a point outside $E$, the transverse grid cell belongs to no defining rectangle along the path. The center can be chosen freely on that cell, so every residual there vanishes.

The log likelihood of a split is $h_I f_I-\log\cosh f_I$. Given the prefix $I$ and $(y,z)$, the conditional mean of $h_I$ under $\rho$ is $\tanh f_I$. This gives the first equality in \eqref{eq:energy}. For the second, telescope the densities themselves. Pairing the increment $\ind_I\rho_I h_I\tanh f_I$ with $F$ gives $|I|\int\rho_I A_I\tanh f_I$. The center drops out by \eqref{eq:variation}. Finally $\int_E\rho=|E|$, which gives the upper bound.
\end{proof}

\subsection*{What a single box must contribute}
Call a probability on a dyadic interval regular if each outer quarter has mass at least $1/8$. Given probabilities $P,Q$ on $J,K$ respectively, define
\[
 \mathcal C_{P,Q}(A)=
 \int A(y,z)(h_J(y)-P h_J)(h_K(z)-Q h_K)\,dP(y)\,dQ(z),
\]
where $P h_J=\int h_J\,dP$. Centering a sign on the two halves gives
\begin{equation}\label{eq:four}
 \mathcal C_{P,Q}(A)=4\int [A]\,
 dP(y_-)\,dP(y_+)\,dQ(z_-)\,dQ(z_+).
\end{equation}
Here the integral is restricted to the specified halves and the restricted measures retain their original masses. This follows by expanding first in $y$ and then in $z$.

For each mark choose a grid subset $G_R\subseteq I$ of usable paths and put $R^+=G_R\times J\times K$. In the Haar application $R^+=R$. In the discrepancy argument we must discard some paths. The first condition below controls all later mixed differences along each retained path. The second asks how much of the current row a product measure can detect.

\begin{prop}\label{prop:local}
Use at most $d$ rows and at most $d$ shapes per row. For a grid function $F$ and sets $R^+$ as above assign numbers $|q_R|\le1$ to the marks. Suppose that for some $L>0$ and $\gamma>0$,
\begin{align}
 \sum_{\substack{j\in\mathcal I\\j\ge i}}\omega_R(A_{I_j(x)})&\le L
 &&(x\in G_R),\label{eq:osc}\\
 q_R\mathcal C_{P,Q}(A_I)&\ge\gamma L q_R^2
 &&(P,Q\text{ regular})\label{eq:signal}
\end{align}
for each $R=I\times J\times K$ of first depth $i$. With $\lambda=10^{-3}/(L\sqrt d)$ in \eqref{eq:split},
\begin{equation}\label{eq:local}
 \sum_{R\in\M}q_R^2\rho(R^+)\ \lesssim_\gamma\ d\,\mathcal B.
\end{equation}
\end{prop}

\begin{proof}[Proof of Theorem~\ref{th:haar} assuming Proposition~\ref{prop:local}]
Assume $M>0$. On a marked transverse rectangle, the row $A_I$ is $a_Rh_Jh_K$ plus an additive function. Indeed any other Haar product surviving the $x$ integral must be constant in at least one transverse variable there. At a later row the transverse depth sum is smaller, so the entire row is additive.

Thus \eqref{eq:osc} holds with $L=4M$. Set $q_R=a_R/M$. Under a regular probability each half has mass at least $1/8$, so the variance of its sign is at least $7/16$. The product of the two variances gives \eqref{eq:signal} with an absolute $\gamma$. Take $G_R=I$ and use Lemma~\ref{lem:tilt} in \eqref{eq:local}. This gives \eqref{eq:haar}, including its factor $|E|$. The case $M=0$ is immediate.
\end{proof}

\section{Proof of Proposition~\ref{prop:local}}\label{sec:proof}

There may be $d$ rows and $d$ shapes in each row. The right side of \eqref{eq:local} allows us only one factor of $d$. We split the entropy into successive drops, one per row. Within each row we use orthogonality in $y$ to test all its shapes together.

\subsection{Successive minima}
Put $\psi(t)=\log(\sinh(t)/t)$, with $\psi(0)=0$. This choice will cancel the normalizing factors in \eqref{eq:sech}. For each listed row $i$ let $V_i$ be the minimum of
\[
 \KL(\nu\|U)+\E_\nu\sum_{\substack{j\in\mathcal I\\j\ge i}}\psi(f_j)
\]
over probability laws with $\nu(R^+)=\rho(R^+)$ for all marks in rows $j\ge i$. All residuals are now fixed. The law $\rho$ is feasible throughout. Hence the first minimum $V$ satisfies $V\le\mathcal B$, since $0\le\psi\le\log\cosh$. For an empty family there is nothing to prove. In this section all row indices run through $\mathcal I$.

Let $V_{i+}$ denote the minimum for the next row, with value zero and law $U$ after the last row. The minimizer $\nu_i$ is positive, since moving from a boundary law towards $\rho$ has entropy derivative $-\infty$. First variation at the next minimum gives
\begin{equation}\label{eq:mult}
 \log\nu_{i+}=-\sum_{j>i}\psi(f_j)+\ell_{i+},
\end{equation}
where $\ell_{i+}$ is a constant plus a linear combination of the later indicators $\ind_{R^+}$. Indeed the derivative is orthogonal to the kernel of the linear constraints. We restore the potential of row $i$ without restoring its constraints. Only later indicators then occur in the multiplier, so it will be additive on every transverse rectangle of row $i$ at fixed $x$. The resulting probability law is
\[
 \mu_i=\nu_{i+}\exp(\delta_i-\psi(f_i)),
 \qquad \delta_i=-\log \E_{\nu_{i+}}e^{-\psi(f_i)}\ge0.
\]
The later constraints give $\E_{\nu_i}\ell_{i+}=\E_{\nu_{i+}}\ell_{i+}=V_{i+}$ by \eqref{eq:mult}. Hence
\begin{equation}\label{eq:drop}
 \kappa_i:=V_i-V_{i+}=\delta_i+\KL(\nu_i\|\mu_i),
 \qquad \sum_i\kappa_i=V .
\end{equation}

Write $d_i=\sum_R q_R^2\ind_{R^+}$, summing over the marks of row $i$, and set $D_i=\E_\rho d_i=\E_{\nu_i}d_i$, $m_i=\E_{\mu_i}d_i$. At any point $d_i\le d$. Applying the entropy inequality $\E_P g\le\KL(P\|Q)+\log\E_Qe^g$ to $g=d_i/d$, and bounding $e^g$ by its chord, gives
\begin{equation}\label{eq:mass}
 D_i\le d\kappa_i+(e-1)m_i.
\end{equation}
For $\kappa_i>1$ use simply $D_i\le d\kappa_i$. We will show for every other row that
\begin{equation}\label{eq:goal}
 m_i\lesssim_\gamma V+d\kappa_i.
\end{equation}
Summing over at most $d$ rows then proves the proposition.

\subsection{Two ways to condition}
Fix $\kappa_i\le1$. The law $\mu_i$ has two useful bounds,
\begin{equation}\label{eq:cost}
 \E_{\mu_i}f_i^2\le12\kappa_i,\qquad
 \KL(\mu_i\|U)+\E_{\mu_i}\sum_{j\ge i}\psi(f_j)\le 8eV.
\end{equation}
The first controls the current row. We use the second to bound the mass of irregular quarters.

For the first inequality use $e^{\psi(t)}\ge1+t^2/6$ and $\E_{\mu_i}e^{\psi(f_i)}=e^{\delta_i}$. For the second we need a comparison of three laws. If $\varphi(t)=t\log t-t+1$, then
\[
 \varphi(r)\le 8e\{\varphi(s)+s\varphi(r/s)\}\qquad(0<r\le es).
\]
For $1/2\le s\le2$, use $\varphi(r)\le(r-1)^2$, $\varphi(s)\ge(s-1)^2/4$ and $s\varphi(r/s)\ge(r-s)^2/(4e)$. For $s<1/2$ use $\varphi(r)\le1<7\varphi(s)$. For $s>2$, convexity bounds $\varphi(r)$ by $\max(1,\varphi(es))$, and $\varphi(es)/\varphi(s)$ decreases from a value below 13. Apply this comparison to $r=\mu_i$, $s=\nu_{i+}$. We have $r/s\le e$ and $\KL(\mu_i\|\nu_{i+})=\delta_i-\E_{\mu_i}\psi(f_i)$. For the later potentials use $\mu_i\le e\nu_{i+}$. Thus
\begin{align*}
 \KL(\mu_i\|U)+\E_{\mu_i}\sum_{j\ge i}\psi(f_j)
 &\le 8e\big(\KL(\nu_{i+}\|U)+\delta_i\big)
   +e\E_{\nu_{i+}}\sum_{j>i}\psi(f_j)\\
 &\le 8e(V_{i+}+\kappa_i)\le 8eV ,
\end{align*}
where we dropped $(1-8e)\E_{\mu_i}\psi(f_i)\le0$.

Given a grid point under $\mu_i$, adjoin independent real variables $T_j$, $j\ge i$, of densities
\begin{equation}\label{eq:sech}
 \tfrac12 e^{\psi(f_j)}\sech t\,\sech(t-f_j).
\end{equation}
Subtracting two hyperbolic tangents gives $\int_{\R}\sech t\,\sech(t-f)\,dt=2f/\sinh f$ by continuity at zero \cite[(7.13)]{W}. Writing $f=f_j$, reflection about $f/2$ shows that the relative entropy of \eqref{eq:sech} against $\tfrac12\sech^2 t$ is $\psi(f)$, since the log ratio of the two secants has mean zero. The same holds for $T'_j=T_j-f_j$. Thus in either coordinate system, $T$ or $T'$, the joint entropy relative to the independent reference variables and uniform grid is at most $8eV$. Denote the joint law by $\mathbb P$ and use its $L^2$ norm below.

\subsection{The product comparison}
Fix the full $x$ coordinate and a mark of row $i$ with $x\in G_R$. Work on $J\times K$. At fixed $x$ every later indicator in \eqref{eq:mult} is zero or a rectangle indicator of transverse depth sum less than $a+b$, hence additive here. The centering functions at all rows $j\ge i$ are additive here as well. Subtracting values on two fixed transverse lines and adding back the common corner gives
\begin{equation}\label{eq:decomp}
 f_j=r_j(y)-t_j(z)+w_j(y,z),\qquad
 \sum_{j\ge i}\un{w_j}\le\lambda L=:\eta .
\end{equation}
The functions in this decomposition are fixed once $x,R$ and the two lines have been chosen. The bound on $J\times K$ follows from \eqref{eq:osc}.

The factors $e^{\psi(f_j)}$ in \eqref{eq:sech} cancel the potentials in $\mu_i$. The joint density in $T$ is therefore proportional to
\[
 e^{\ell_{i+}}\prod_{j\ge i}\sech T_j\,\sech(T_j-f_j).
\]
Introduce the translated variables
\[
 s=T+t(z),\qquad s'=T'+r(y)=s-w(y,z).
\]
At a common argument $s$, the two densities $W^+$ and $W^-$ relative to uniform transverse measure and Lebesgue measure in the new variables are
\begin{align*}
 W^+&=W^0\prod_{j\ge i}
 \frac{\sech(s_j-r_j(y)-w_j)}{\sech(s_j-r_j(y))},\\
 W^-&=W^0\prod_{j\ge i}
 \frac{\sech(s_j-t_j(z)+w_j)}{\sech(s_j-t_j(z))}.
\end{align*}
With the same constant as in the two joint densities, $W^0$ is proportional to
$e^{\ell_{i+}}\prod_j\sech(s_j-r_j(y))\sech(s_j-t_j(z))$.
At fixed $s$ write $P_s,Q_s$ for its normalized factors on $J,K$. We retain the full mass of $W^0$ on the rectangle. Since $\log\sech$ is 1-Lipschitz, each density ratio $W^\pm/W^0$ lies between $e^{-\eta}$ and $e^\eta$.

\subsection{Paying for irregular quarters}
At the observed value $s=T+t(z)$, call the rectangle regular if both $P_s$ and $Q_s$ are regular. We claim that
\begin{equation}\label{eq:bad}
 b_i:=\sum_{R\text{ in row }i}q_R^2
 \mathbb P\bigl((x,y,z)\in R^+,\ \text{rectangle irregular}\bigr)
 \lesssim V .
\end{equation}

Table~\ref{tab:tests} records which variables we fix in the two tests. The notation $y_{\le a}$ means the first $a$ binary digits of $y$.

\begin{table}[!ht]
\centering
\caption{Conditioning and probability bounds for a deficient quarter.}
\label{tab:tests}
\medskip
\renewcommand{\arraystretch}{1.3}
\setlength{\tabcolsep}{11pt}
\begin{tabular}{cccc}
\hline
Interval & Data fixed & Shift fixed & Probability at most\\
\hline
$J$ & $x,z,T,y_{\le a}$ & $s=T+t(z)$ & $e^{2\eta}/8$\\
$K$ & $x,y,T',z_{\le b}$ & $s'=T'+r(y)$ & $e^{4\eta}/8$\\
\hline
\end{tabular}
\end{table}

Suppose first that an outer quarter of $J$ has $P_s$-mass below $1/8$. Given $x,z,T$ and the first $a$ bits of $y$, the parent and $s$ are fixed. Under the true conditional law the same quarter has probability at most $e^{2\eta}/8$ by the comparison for $W^+$.

For $K$ the variable $s$ can depend on the very digits being tested. Condition instead on $x,y,T'$ and the first $b$ bits of $z$. This fixes $s'$. At the sample under consideration $\|s-s'\|_1\le\eta$, so moving from $Q_s$ to $Q_{s'}$ changes probabilities by factors at most $e^{2\eta}$. Indeed the unnormalized $z$ factor is a fixed function of $z$ times $\prod_j\sech(s_j-t_j(z))$. Comparing next with $W^-$ costs another $e^{2\eta}$. Thus a deficient quarter at the observed $s$ forces a quarter with true conditional probability below $e^{4\eta}/8<3/16$.

In either case the two-bit conditional distribution differs from uniform by at least $1/16$ in total variation. By Pinsker's inequality its relative entropy is at least $1/128$. It is this last event that is measurable before the two bits are drawn. The original failure need not be.

For each $a$ let $K_a^y$ denote the divergence of the next two $y$ bits from uniform given the first line of Table~\ref{tab:tests}. At fixed row and depth $a$ the boxes are disjoint and $q_R^2\le1$. The contribution of deficient $y$ quarters to $b_i$ is at most $128\sum_a\E K_a^y$. By the chain rule the expected cost of each window is the sum of two successive bit costs, and each bit occurs at most twice. Thus $\sum_a\E K_a^y\le2\cdot8eV$. The second line gives the same bound for $z$, proving \eqref{eq:bad}.

\subsection{Testing a row}
For each $a$, on the regular part of $R^+$ of that shape set
\[
 L_a^0=q_R(h_J-P_sh_J)(h_K-Q_sh_K),\qquad
 L_a=(W^0/W^+)L_a^0 ,
\]
and set both functions to zero elsewhere. Let $\Pi_a$ denote conditional expectation given $x,z,T$ and the first $a$ bits of $y$. With these data fixed, $s$, the parent and regularity are known. Thus $L_a^0$ needs only the next bit of $y$. The corrected function $L_a$ may use all the bits, but the correction restores the product density. On a regular parent,
\[
 \Pi_a L_a=\frac{\int_J W^0 L_a^0\,dy}{\int_J W^+\,dy}=0
\]
by centering under $P_s$. Off these parents it is zero as well.

The terms $(1-\Pi_a)L_a^0$ are orthogonal martingale differences. The pointwise error on a mark is at most $4|q_R|(e^\eta-1)$. By contraction of the orthogonal projections and Cauchy--Schwarz over at most $d$ depths,
\begin{align*}
 \left\|\sum_a L_a\right\|_2
 &\le \left\|\sum_a(1-\Pi_a)L_a^0\right\|_2+
 \sum_a\|(1-\Pi_a)(L_a-L_a^0)\|_2\\
 &\le \bigl(4+4(e^\eta-1)\sqrt d\bigr)\sqrt{m_i}
 \lesssim\sqrt{m_i}.
\end{align*}

Pair the sum with $f_i$. At fixed $x,s$, integrate first over the transverse rectangle. Since $L_a W^+=L_a^0 W^0$ there, the additive terms disappear, leaving $\lambda q_R\mathcal C_{P_s,Q_s}(A_I)$ per unit of reference mass. On the regular part this is at least $\lambda\gamma L q_R^2$. The reference mass there is at least $e^{-\eta}$ times the true mass. Thus by \eqref{eq:cost},
\[
 e^{-\eta}\lambda\gamma L(m_i-b_i)
 \le \E_{\mathbb P}\Big[f_i\sum_a L_a\Big]
 \lesssim \sqrt{m_i\kappa_i}.
\]
Since $\lambda L=10^{-3}/\sqrt d$, this and \eqref{eq:bad} give \eqref{eq:goal} by Young's inequality. This proves Proposition~\ref{prop:local}.

\section{Empty boxes and arbitrary weights}\label{sec:boxes}

Write $A=2^{-n}$ and take $F$ to be the grid average of $D_\mu+v$, for any $v\in\A$. The norm can only decrease. We first compute the row on a box $R=I\times J\times K$ of volume $A$ with no node in its interior. A point term omits at least one coordinate on $R$ and so contributes only an additive term to each row $A_{I'}$ on $J\times K$, $I'\subseteq I$. This includes points on the boundary, up to null sets. The same is true of $v$.

Put $\tau_{I'}(s)=\ind_{I'}(s)\operatorname{dist}(s,\partial I')/|I'|$. Before transverse averaging, the row from the target is
\begin{equation}\label{eq:tent}
 \int \tau_{I'}(s)\ind_{\{u<y,\ v'<z\}}\,d\mu(s,u,v').
\end{equation}
In fact $\avg_{I'} h_{I'}(x)\ind_{\{s<x\}}=-\tau_{I'}(s)$, and the target has a minus sign. The $x$ averaging on our grid preserves the row at every tested depth.

For $I'$ of depth at most $n$ this gives $\omega_R(A_{I'})\le\mu(I'\times J\times K)/2$. In the ordered difference $[A_I]$ the transverse integral runs over $[y_-,y_+)\times[z_-,z_+)$. It is nonnegative and, when both pairs are in opposite outer quarters, it is at least $\mu(R_{\rm mid})/4$, where $R_{\rm mid}=I_{\rm mid}\times J_{\rm mid}\times K_{\rm mid}$ is the product of the open middle halves (Figure~\ref{fig:tent}). A four-point difference of cell averages is the average of four-point differences, with one sample per argument in its cell. Use identical samples for arguments in a common cell. The grid respects the quarter boundaries. Thus \eqref{eq:four} gives, for regular $P,Q$,
\begin{equation}\label{eq:positive}
 \mathcal C_{P,Q}(A_I)\ge 8^{-4}\mu(R_{\rm mid}).
\end{equation}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \definecolor{ink}{RGB}{10,83,93}
 \begin{scope}[xscale=.95]
 \fill[ink!16] (1,0)--(1,.9)--(2,1.8)--(3,.9)--(3,0)--cycle;
 \draw[densely dotted,gray] (0,.9)--(3,.9) (0,1.8)--(2,1.8);
 \draw[thin,gray,dashed] (1,0)--(1,.9) (3,0)--(3,.9);
 \draw (0,0)--(0,2.02);
 \draw[->] (-.10,0)--(4.28,0) node[right] {$s$};
 \draw[thick,ink] (0,0)--(2,1.8)--(4,0);
 \node[left] at (0,.9) {$\tfrac14$};
 \node[left] at (0,1.8) {$\tfrac12$};
 \node[above] at (2,1.8) {$\tau_I$};
 \node[below] at (2,0) {$I$};
 \end{scope}
 \begin{scope}[shift={(5.95,-.17)},xscale=.90,yscale=.64]
 \fill[ink!6] (.4,.36) rectangle (3.60,3.64);
 \fill[ink!22] (1,1) rectangle (3,3);
 \draw (0,0) rectangle (4,4);
 \draw[thin,dashed,gray] (1,0)--(1,4) (3,0)--(3,4) (0,1)--(4,1) (0,3)--(4,3);
 \draw[thick,ink] (.4,.36) rectangle (3.60,3.64);
 \foreach \x/\y in {.4/.36,.4/3.64,3.60/.36,3.60/3.64}
   \node[fill=ink,circle,inner sep=1.3pt] at (\x,\y) {};
 \node[ink] at (.69,.67) {$+$};
 \node[ink] at (.69,3.33) {$-$};
 \node[ink] at (3.31,.67) {$-$};
 \node[ink] at (3.31,3.33) {$+$};
 \node[font=\footnotesize] at (2,2) {$J_{\rm mid}\!\times K_{\rm mid}$};
 \node[below] at (.4,0) {$y_-$};
 \node[below] at (2,0) {$J$};
 \node[below] at (3.6,0) {$y_+$};
 \node[left] at (0,.36) {$z_-$};
 \node[left] at (0,3.64) {$z_+$};
 \node[right] at (4,2) {$K$};
 \end{scope}
 \begin{scope}[shift={(11.55,-.17)},xscale=.73,yscale=.64]
 \fill[ink!16] (0,1.6) rectangle (4,4);
 \draw (0,0) rectangle (4,4);
 \draw[gray,densely dashed] (-1.18,1.6)--(4,1.6) (-1.18,1.6)--(-1.18,4.2);
 \node[fill=ink,circle,inner sep=1.6pt] at (-1.18,1.6) {};
 \node[below=1pt] at (-1.18,1.6) {$p$};
 \node[align=center,font=\footnotesize] at (2,2.8) {constant in $y$};
 \node[below] at (2,0) {$J$};
 \node[right] at (4,2) {$K$};
 \end{scope}
\end{tikzpicture}
\caption{On the middle half, $\tau_I\ge1/4$ (left). The signed corners enclose $J_{\rm mid}\times K_{\rm mid}$ (center). A node projecting to the left of $J$ contributes a function constant in $y$, which cancels (right).}
\label{fig:tent}
\end{figure}

\subsection*{Lebesgue measure}
Choose $n=\lceil\log_2(2m)\rceil$ and mark all empty boxes of volume $A$. At least half of each shape is marked. Along every first-coordinate path through a mark,
\[
 \sum_{j=i}^n \mu(I_j(x)\times J\times K)\le 2A .
\]
Take $L=A$, $q_R=1$, $d=H$ and $G_R=I$. Since $\mu(R_{\rm mid})=A/8$, \eqref{eq:positive} verifies \eqref{eq:signal} with an absolute constant. Proposition~\ref{prop:local} and Lemma~\ref{lem:tilt} give
\[
 H^2\lesssim\sum_R\rho(R)\lesssim H\mathcal B
 \lesssim H\lambda\un F .
\]
Here the sum is over the marked boxes. As $\lambda=10^{-3}/(A\sqrt H)$ this proves \eqref{eq:disc}.

\subsection*{Selecting boxes for a general measure}
Assume $\mu\ge h\,dx\,dy\,dz$ with $0\le h\le M$ and $\int h=\beta>0$, reducing $h$ by a constant factor if necessary. Throughout this proof constants may depend on $M,\beta$. Choose $n=\lceil\log_2(C_0 m)\rceil$ for a sufficiently large $C_0$. We claim that for some constants $C,c_0>0$ we can mark empty boxes satisfying
\begin{equation}\label{eq:marks}
 \int_{R_{\rm mid}}h\ge\beta A/32,\qquad \mu(R)\le CA,\qquad
 \sum_{R\in\M}|R|\ge c_0 H^2 .
\end{equation}

Under the probability law with density $h/\beta$, the relative entropy of the grid digits against fair independent bits is at most $\log(M/\beta)$. For each shape the event of lying in the middle halves depends on six digits, the next two on each axis being different. Write $p_s$ for its probability at shape $s$. Order all digits once and split their relative entropy by the chain rule. For the marginal on any six digits the chain costs can only decrease, by convexity under removal of conditioning. Each digit occurs in at most $2H$ of our six-digit sets. Pinsker's inequality gives
\[
 \sum_s(p_s-1/8)^2\le H\log(M/\beta).
\]
For $H$ sufficiently large at least half the shapes have $p_s\ge1/16$. On each such shape the boxes passing the first test in \eqref{eq:marks} occupy volume at least $\alpha=\beta/(32M)$, since the discarded middle halves carry $h$-mass at most $\beta/32$. The boxes failing the second test cost at most $1/C$, and occupied boxes at most $mA$. Take $C=4/\alpha$ and choose $C_0$ so that $mA\le\alpha/4$ and $H$ is large enough. This proves \eqref{eq:marks} with $c_0=\alpha/8$.

\subsection*{Counting exceptional paths}
Fix a large integer $l_0$. A path $x\in I$ belongs to $G_R$ if
\begin{equation}\label{eq:path}
 \sum_{j=i}^{n}\mu(I_j(x)\times J\times K)\le C(l_0+4)A.
\end{equation}
Membership depends only on $I_n(x)$. A failure at depth $i$ has a witness of length $l\ge l_0$, $i+l\le n$, with
\begin{equation}\label{eq:witness}
 \mu(I_{i+l}(x)\times J\times K)> CA\,2^{-l/2}.
\end{equation}
Otherwise the first $l_0$ terms cost at most $Cl_0A$ and the remaining geometric sum is less than $4CA$.

\begin{lem}\label{lem:path}
For $l_0$ large enough in terms of $c_0$, every grid law $\rho$ satisfies
\[
 \sum_{R\in\M}\rho(R\setminus R^+)
 \le \tfrac12c_0H^2+\frac{4H}{\log 2}\KL(\rho\|U).
\]
\end{lem}
\begin{proof}
We adapt the disjoint-window argument of \cite[Lemma~7.3]{W}. Fix $y,z$ and a depth $a$ of $J$. Given $i$, the depth of $K$ must be $n-i-a$. Count by $B_a$ the failed starts $i$ at which the box containing the point is marked but \eqref{eq:path} fails. With $x$ uniform, condition on its first $i$ bits. The probability that the parent is marked and \eqref{eq:witness} holds for a given $l$ is at most $2^{-l/2}$. Indeed the $2^l$ descendants share mass at most $CA$ if the parent is marked. The event uses only the first $i+l$ bits. For any fixed disjoint collection of windows $[i,i+l)$, conditioning from the last window backwards gives a simultaneous probability at most $2^{-\sum l/2}$.

Choose any witness at the leftmost failed start, skip the starts inside its window, and repeat. The windows are disjoint and $B_a\le\sum l$. Their selection uses future bits, so we sum over all possible disjoint collections, including the empty one. For $t=(\log 2)/4$ we obtain
\[
 \E_U e^{tB_a}
 \le\sum_{\text{disjoint collections}}\prod_{[i,i+l)}2^{-l/4}
 \le\left(1+\sum_{l\ge l_0}2^{-l/4}\right)^H .
\]
In the last step each starting position may be skipped or given any length. The bound is independent of $y,z$. Now
$t\E_\rho B_a\le\KL(\rho\|U)+H\sum_{l\ge l_0}2^{-l/4}$.
Sum over $a$ and choose the series to be at most $tc_0/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:disc}]
Use the marks in \eqref{eq:marks}, with $l_0$ as in Lemma~\ref{lem:path}. Set $L=C(l_0+4)A$, $q_R=1$ and $d=H$. Conditions \eqref{eq:osc} and \eqref{eq:signal} follow from \eqref{eq:tent}, \eqref{eq:path} and \eqref{eq:positive}. Here $\gamma$ depends only on $M,\beta$. The tilt preserves the masses of the entire boxes, whereas Proposition~\ref{prop:local} estimates the masses of their good parts. Combining them gives
\[
 \tfrac12c_0 H^2\le
 \sum_R \rho(R^+)+\frac{4H}{\log 2}\KL(\rho\|U)
 \lesssim H\mathcal B\lesssim H\lambda\un F.
\]
As $A\asymp m^{-1}$ and $\lambda\asymp1/(A\sqrt H)$, this proves the assertion.
\end{proof}

\section{Consequences for approximation and integration}

\begin{cor}\label{cor:signed}
Estimate \eqref{eq:disc} holds for any fixed finite signed measure with a nonzero absolutely continuous part, with a constant depending on the measure.
\end{cor}
\begin{proof}
Write $\mu=g\,dx\,dy\,dz+\sigma$, with $\sigma$ singular. It suffices to find many boxes on which $\mu$ is close in total variation to a constant density. Let $\xi=2^{-12}$. After an overall sign change choose $c>0$ such that $\{|g-c|\le\xi c/8\}$ has volume $v_0>0$. Such intervals of values cover the positive half-line with a countable subfamily. Choose a dyadic step function $g_0$ and a compact null set $K_0$ with
\[
 \int|g-g_0|\le\xi c v_0/64,\qquad
 |\sigma|(K_0^c)\le\xi c v_0/64 .
\]
Use only shapes with all depths at least $\lfloor n/6\rfloor$. There are still $\gtrsim H^2$ such shapes. For $n$ sufficiently large, $\{|g_0-c|\le\xi c/4\}$ is a union of boxes of each shape and has volume at least $7v_0/8$. Those meeting $K_0$ occupy volume at most $v_0/8$ by compactness and the uniform decay of their diameters. Discard also the boxes with
\[
 \int_R |g-g_0|+|\sigma|(R\setminus K_0)>\xi c A/2.
\]
They cost at most $v_0/16$. Choosing $C_0$ large enough that occupied boxes cost at most $v_0/8$ leaves at least $v_0/2$ in volume per shape, with $|\mu-c\,dx\,dy\,dz|(R)\le\xi c A$.

Use $|\mu|$ for the cap and in \eqref{eq:path}. In \eqref{eq:four} the constant density contributes a nonnegative difference, at least $cA/16$ on opposite outer quarters. Indeed, $\int_I\tau_I(s)\,ds=|I|/4$ and the two transverse gaps are at least $|J|/2$ and $|K|/2$. Its pairing is at least $4(cA/16)8^{-4}=2^{-14}cA$. The remaining difference has absolute value at most $\xi cA/2$ throughout. Four times the product of the four half masses is at most $1/4$, so the error is at most $2^{-15}cA$. This proves \eqref{eq:signal}. The rest of the proof is unchanged.
\end{proof}

\begin{cor}\label{cor:boxes}
If $f\in C^3([0,1]^3)$ and $\partial_x\partial_y\partial_z f$ is nonzero somewhere, then for every $m\ge2$, all boxes $B_j$ and all real numbers $b_j$,
\[
 \inf_{v\in\A}\left\|f-v-\sum_{j=1}^m b_j\ind_{B_j}\right\|_\infty
 \ \gtrsim_f\ \frac{(\log m)^{3/2}}m .
\]
\end{cor}
\begin{proof}
Up to terms in $\A$, $f$ is the cumulative function of its mixed derivative. Each box indicator is a signed sum of at most eight upper-orthant indicators almost everywhere. Apply Corollary~\ref{cor:signed} with $8m$ nodes, allowing zero weights.
\end{proof}

\subsection*{Atomless coordinate measures}
Theorem~\ref{th:disc} extends to targets with a nonzero absolutely continuous part relative to a product of three atomless probabilities. Let $F_j$ be their continuous distribution functions and put $Q=(Q_j)_{j=1}^3$, where $Q_j(s)=\inf\{t:F_j(t)\ge s\}$ for $0<s<1$. The map $(F_j)_{j=1}^3$ sends the product law to Lebesgue measure, so a dominated component of mass $\beta$ and density at most $M$ retains both bounds. Since $p<Q_j(s)$ exactly when $F_j(p)<s$, $D_\mu\circ Q$ is the discrepancy for the transformed target and nodes. Any transformed node with a coordinate equal to one contributes zero and may be replaced by a zero-weight node at the origin.

For the essential supremum with $v\in\A$, take a mixed difference of $D_\mu$ over eight corners with positive coordinates. It is bounded by $8\un{D_\mu+v}$. Indeed the perturbation cancels, and one can approach the six thresholds from below through choices where the norm bound holds at all eight corners, by Fubini. In each coordinate subtract the value at $Q_j(1/2)$ from that at $Q_j(s_j)$. The result is $D_\mu\circ Q$ plus a function in $\A$. The bound for the transformed measure thus gives the assertion with a factor of eight loss.

\subsection*{Periodic cubature}
Consider the periodic class $W_1^1$ of \cite[\S9.2]{W}. Its elements are convolutions $k^{\otimes 3}*\phi$ on the unit torus, where $\|\phi\|_1\le1$ and the one-periodic kernel is $k(t)=1+\pi-2\pi t$ for $0<t<1$. For real weights $w_j$ and nodes $p_j$, the worst-case integration error on this class is at least $c(\log m)^{3/2}/m$.

Indeed, Fubini, $L^1$ duality and reflection in the three variables give the error as
\[
 \left\|\sum_j w_j\prod_{a=1}^3 k(x_a-\tau_{ja})-1\right\|_\infty,
 \qquad \tau_j=-p_j\pmod1 ,
\]
as in \cite[(9.2)]{W}. The operator $Tf=(f-\int f)/(2\pi)+x\int f$ from the proof of \cite[Corollary~9.3]{W} has norm at most $1+1/\pi$ on $L^\infty$. It sends $1$ to $x$ and $k(x-\tau)$ to $\ind_{\{\tau<x\}}+\tau-1/2$ almost everywhere. The threefold product therefore gives the discrepancy for the reflected nodes up to terms in $\A$. The result follows from Theorem~\ref{th:disc}. See also Temlyakov \cite[(4.2) and Theorem~4.3]{T} for the comparison of optimal errors.

\section{Varying the coefficient scale}\label{sec:scales}

By applying \eqref{eq:haar} with $d=H$ to the bands $2^jt\le |a_R|<2^{j+1}t$, $j\ge0$, and summing the resulting geometric series, we have
\begin{equation}\label{eq:weak}
 tD(t)\lesssim\sqrt H B,\qquad
 D(t)=\sum_{\substack{R\in\mathcal D_n\\|a_R|\ge t}}|R|.
\end{equation}
When $B>0$, integrate this bound from $B/H^{3/2}$ to $B$, using $D(t)\le S$ below the cutoff and $|a_R|\le B$ by orthogonality. This recovers the single logarithm of \cite{N} for the truncation in \eqref{eq:open}. One tilt can also handle several scales. We give a condition under which each nonzero marked coefficient can be charged at its own scale.

At each first-coordinate interval $I$ in a marked row, join two transverse grid cells if they lie in the same rectangle $J\times K$ of a mark at $I$ or an ancestor of $I$. Take connected components. Along a descending path they may merge but cannot split. Call a component active if it contains such a rectangle.

\begin{prop}\label{prop:scales}
Use the marks and depth bounds in Theorem~\ref{th:haar}. For each active component $C$ at $I$ choose $M_{I,C}>0$ with $|a_R|\le M_{I,C}$ for every mark $R=I\times J\times K$ with $J\times K\subseteq C$. Suppose that whenever $I'$ is a descendant of $I$ and $C\subseteq C'$ are corresponding active components, $M_{I',C'}\le M_{I,C}$. With $M_R=M_{I,C}$ for the component of $J\times K$ at $I$,
\[
 \sum_{R\in\M}|R|\frac{a_R^2}{M_R}
 \ \lesssim\ \sqrt d\,|E|B.
\]
\end{prop}

\begin{proof}
Apply the tilt with $G_R=I$ to $G=\sum_{R\in\M}(a_R/M_R)h_R$ with $L=4$. As in the proof of Theorem~\ref{th:haar}, the hypotheses of Proposition~\ref{prop:local} hold with the coefficients of $G$ as $q_R$. The centering space is a direct sum over components. Put
\[
 e_{I,C}=|I|\int_C\rho_I f_I\tanh f_I\ge0 .
\]
Inactive components have zero residual. Pair the increments with the original $F$. On each active component its row agrees with $M_{I,C}$ times the row of $G$ modulo the centering space. Indeed a coarser term or an unmarked term in this row is additive on every defining rectangle, by the depth count and disjointness for a common shape. Equation~\eqref{eq:variation} applies separately on each component. Thus
\[
 \sum_{I,C}M_{I,C}e_{I,C}
 =\lambda\int(\rho-1)F\le2\lambda |E|B .
\]

For $t>0$ retain just the terms of $G$ with $M_R\ge t$, keeping the original marks, rows, spaces and $\lambda$. In any excluded component the new residual vanishes. In a retained component every active ancestor meeting it was retained. Induction down the tree therefore gives the same incoming density there, hence the same minimizer and residual as before. Proposition~\ref{prop:local}, with $q_R$ the truncated coefficient, and the energy identity give
\[
 \sum_{M_R\ge t}|R|(a_R/M_R)^2
 \lesssim d\sum_{M_{I,C}\ge t} e_{I,C}.
\]
Integrating in $t$ and using the weighted energy identity proves the estimate.
\end{proof}

\section{A planar reformulation of the discrepancy problem}\label{sec:prefix}

Adding a time coordinate to a sequence is a classical way of transferring discrepancy bounds \cite[\S9.3]{W}. For real weights, the same device counts changes to the weights of earlier points.

Fix a sequence of points $p_j\in[0,1)^2$. At step $k$ assign real weights $q_{j,k}$ to $p_j$, $1\le j\le k$. Write
\begin{align*}
 E_k&=\sup_{x\in[0,1]^2}
 \left|\sum_{j\le k}q_{j,k}\ind_{\{p_j<x\}}-kx_1x_2\right|,\\
 R_N&=\sum_{k\le N}\#\{j<k:q_{j,k}\ne q_{j,k-1}\}.
\end{align*}
Set $E_0=0$. The weights are unnormalized. A rescaling counts once for every coefficient that changes, and weights equal to zero are allowed.

\begin{prop}\label{prop:prefix}
If $E_k=O(\log(2k))$ for all $k$, then $R_N\gtrsim N\sqrt{\log N}$ for sufficiently large $N$, with the constant depending on the error bound. The following assertions are equivalent.
\begin{enumerate}
 \renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
 \item For every $m\ge2$ there is an $m$-node rule with real weights and star discrepancy $O((\log m)^{3/2}/m)$ for Lebesgue measure in three dimensions.
 \item Some planar sequence and weights satisfy $E_k=O(\log(2k))$ and $R_N=O(N\sqrt{\log(2N)})$.
\end{enumerate}
\end{prop}

\begin{proof}
Put $q_{k,k-1}=0$. For $j\le k\le N$ put weight $(q_{j,k}-q_{j,k-1})/N$ at $((k-1)/N,p_j)$, omitting zero increments. At time threshold $s$, summation telescopes to the planar rule for $k=\lceil Ns\rceil$, divided by $N$. Since $|k-Ns|<1$, Theorem~\ref{th:disc} with zero padding gives
\begin{equation}\label{eq:updates}
 1+\max_{k\le N}E_k
 \ \gtrsim\ \frac{N(\log N)^{3/2}}{N+R_N},\qquad N\ge2 .
\end{equation}
This proves the first assertion. For the implication from (ii) to (i), take $N=\lfloor c m/\sqrt{\log(2m)}\rfloor$ for a small enough fixed $c$ and large $m$. The rule uses at most $m$ nodes and has the required error. The finitely many smaller sizes change only the constant.

Conversely, suppose (i) holds. Choose the first four points arbitrarily and use zero weights for $k<8$. For each dyadic $N\ge8$ choose the points with indices $N/2<j\le N$ as follows. Use $N/4$ slots for the planar projections of a rule in (i), of size $N/4$. Write $Q(s,x)$ for its cumulative function with time threshold $s$. Use the other $N/4$ slots for a planar probability rule $P$ of discrepancy $O((\log N)/N)$. For instance take the binary net pairing all binary strings of length $\log_2(N/4)$ with their reversals \cite{BF}. These index sets are disjoint as $N$ varies.

For $N\le k<2N$ all other weights are zero. Divide this range into blocks of length $L=\lceil N/\sqrt{\log N}\rceil$, allowing a shorter last block. At the $r$th offset in a block starting at $b$, use the planar rule with cumulative function
\[
 bP(x)+LQ(r/L,x),\qquad k=b+r,\qquad 0\le r<L .
\]
The two terms approximate $bx_1x_2$ and $rx_1x_2$ with errors $O(b\log N/N)$ and $O(L(\log N)^{3/2}/N)$, respectively. Both errors are $O(\log N)$. Within a block each projected weight switches on at most once. Even allowing a full reset at the start of every block, the number of changes in the range is $O(N\sqrt{\log N})$. Summing over dyadic $N$ proves (ii).
\end{proof}

If earlier weights never change, \eqref{eq:updates} gives $E_k\gtrsim(\log k)^{3/2}$ infinitely often. The same conclusion holds with $x_1x_2$ replaced by $\nu([0,x))$ for any planar probability $\nu$ with a nonzero absolutely continuous part. Use the target $ds\otimes\nu$ in the lifting argument.

\section{Concluding remarks}

Can \eqref{eq:weak} be strengthened to
\[
 tD(t)^{3/4}\lesssim B\qquad(t>0)?
\]
This asks for more on sparse sets than \eqref{eq:open} gives directly. Integrating $\min\{S,(CB/t)^{4/3}\}$ would give $O(BS^{1/4})$ and thus \eqref{eq:open}. Random full signs show that the exponent $3/4$ could not be increased.

Can real weights attain the order $(\log m)^{3/2}/m$ for Lebesgue measure? By Proposition~\ref{prop:prefix} this is equivalent to keeping $E_k=O(\log(2k))$ with an average of $O(\sqrt{\log(2N)})$ changes per step through time $N$. One may reset all the weights occasionally. Even positive planar weights can have negative increments, so this would leave the equal-weight question open.

\section*{AI statement}
GPT-6.3 Astra, Gemini 4 Carbon, Claude Fable 5.2 and Claude Opus 5.5 assisted with this work. Their contributions included developing and checking the proofs, preparing the manuscript and its diagram, and reviewing the mathematical arguments. The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}